\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{445990}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Losing beacons on a ring},pdfauthor={Jaden Wong},pdfsubject={Optimal gaps and counting placements after consecutive losses}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Discrete optimization}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Losing beacons on a ring\par}
\vspace{.55em}
\noindent{\Large Optimal gaps and counting placements after consecutive losses\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05D99}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Place $m$ beacons at distinct sites of an integer ring of length $n$. After the loss of $w-1$ consecutive beacons the worst possible surviving gap has minimum $\lceil wn/m\rceil$. We count every placement attaining this value by recovering the gaps from the slacks of their length-$w$ sums. For fixed $m,w$ the count with a beacon at zero is eventually polynomial on each residue class modulo $m/\gcd(m,w)$. We give the leading coefficient, a rotation count and finite tables in eight parameter regimes.
\end{abstract}
\section{Robust spacing}
A beacon serves the ring until its next clockwise neighbor. A failure merges two service intervals. Suppose any run of $w-1$ successive beacons may fail, where $2\le w<m\le n$. Measure the longest resulting service interval in unit steps. The position of the failure is chosen after all beacon locations are fixed.

Index the beacons in clockwise order. Their intervening positive gaps $x_0,\ldots,x_{m-1}$ sum to $n$. Starting at a surviving beacon and losing the following $w-1$ gives the interval
\[
 X_i=x_i+\cdots+x_{i+w-1}
\]
with cyclic subscripts. Every untouched interval is bounded by some such sum, so the worst loss gives $\max_i X_i$. The same objective covers arbitrary sets of at most $w-1$ failures. Each merged gap involves at most $w$ original gaps and can be extended to a full window.

Maximally even sets, studied by Clough and Douthett \cite{even}, provide a useful comparison. Rounding evenly spaced points controls distances over many different numbers of steps at once. Our optimization fixes only one step count. It therefore includes some very uneven individual gaps. For instance with six beacons on twelve sites and one failure, repeating the pair $(1,3)$ is as good as taking every gap equal to two.

\begin{prop}
The optimum worst gap is $B=\ceil{wn/m}$.
\end{prop}
\begin{proof}
Every gap enters $w$ windows. The maximum is integral and at least their average. Conversely set $x_i=\floor{(i+1)n/m}-\floor{in/m}$. These positive differences are periodic of period $m$ and telescope over a window to at most $\ceil{wn/m}$.
\end{proof}

\section{Which slack vectors can occur?}
Let $F(n,m,w)$ count optimal gap vectors with a distinguished starting beacon at site zero. For counting periodic blocks later we allow any $w\ge1$ in this algebraic definition, reading a window across as many periods as necessary. The averaging and rounding proof remains valid.

Write
\[
 g=\gcd(m,w),\qquad \ell=m/g,\qquad s=mB-wn .
\]
Then $0\le s<m$ and $g$ divides $s$. Define $y_i=B-X_i$. These nonnegative slacks sum to $s$. Sliding the window one step gives
\begin{equation}\label{slide}
 x_{i+w}-x_i=y_i-y_{i+1}.
\end{equation}
The step $w$ visits all $\ell$ indices in a residue class modulo $g$ before returning. Summing \eqref{slide} on that class forces its slack sum to equal the sum on the next class. Thus each class has sum $s/g$.

Let $\mathcal Y_s$ consist of all nonnegative integer vectors with these class sums. For $y\in\mathcal Y_s$ solve \eqref{slide} separately on each cycle, starting with value zero, adding the indicated differences and subtracting the minimum on that cycle at the end. Closure follows from the equal class sums. Call the resulting nonnegative vector $v(y)$ and put $a(y)=\sum_i v_i(y)$. The answer is independent of the starting index because any two solutions differ by a constant on each cycle.

\begin{thm}\label{count}
For every $y\in\mathcal Y_s$ the number $q_y=(n-a(y))/\ell$ is integral. With a summand interpreted as zero for $q_y<g$,
\[
 F(n,m,w)=\sum_{y\in\mathcal Y_s}\binom{q_y-1}{g-1}.
\]
\end{thm}
\begin{proof}
The window sums of $v$ plus the associated slacks are constant by \eqref{slide}. Denote their common value by $C$. Summing gives $mC=wa(y)+s$. Subtracting $mB=wn+s$ gives $m\mid w(n-a(y))$. Cancellation of $g$ proves the integrality assertion.

Any positive solution of \eqref{slide} is $v$ plus an integer constant $b_j$ on each class $j$. Since each class minimum is zero, all $b_j$ must be positive. The total is $n$ precisely when $\sum_j b_j=q_y$. For such a choice the new window sums plus slacks are constant, and summing shows their common value is $B$. Hence the slacks really are $y$. Conversely any optimal vector recovers exactly these class minima and its unique slacks. Positive compositions of $q_y$ into $g$ parts give the displayed coefficient.
\end{proof}

\section{Dependence on the circumference}
For fixed $m,w$, increasing $n$ by $\ell$ increases $B$ by $w/g$ and leaves $s$ unchanged. In a fixed residue class the list of $a(y)$ is therefore finite and constant. Once $n\ge m+\max_y a(y)$, all summands in Theorem~\ref{count} are ordinary polynomials in $n$. Their sum has degree $g-1$ and leading coefficient
\[
 \frac{1}{(g-1)!\,\ell^{g-1}}
 \binom{s/g+\ell-1}{\ell-1}^{g}.
\]
Indeed each class independently distributes $s/g$ slack units among $\ell$ indices. In the coprime case this gives eventual constancy on each residue class. For zero slack the sole normalized vector is zero. Every optimal vector repeats a positive block of length $g$ whose entries sum to $n/\ell$.

A sufficient threshold can be read without enumerating the vectors. On each cycle the sum of all positive increments is at most the sum of the $y_i$ there, namely $s/g$. The range on that cycle cannot exceed this amount. At least one normalized entry vanishes on each cycle, so $a(y)\le (\ell-1)s$. Thus $n\ge m+(\ell-1)s$ suffices for the polynomial formula. The bound can be conservative.

\section{Fixed sites and rotations}
Each subset with a distinguished beacon can be obtained by choosing its site and its ordered gap list. Forgetting the distinction gives $nF(n,m,w)/m$ subsets on the labelled ring. A rotation class of subsets corresponds to a cyclic shift class of gap lists. Reversal of orientation is not imposed.

For a shift by $j$ gap positions put $e_j=m/\gcd(j,m)$. A fixed list repeats $e_j$ copies of a block, which requires $e_j\mid n$. Its objective is the same window maximum computed periodically on that block, since the ratio of circumference to length is unchanged. Therefore the number of rotation classes is
\[
 \frac1m\sum_{\substack{0\le j<m\\ e_j\mid n}}
 F(n/e_j,m/e_j,w).
\]
To see the averaging directly, a class of size $d$ contains $d$ lists, each fixed by $m/d$ shifts, and contributes exactly one to the average.

For $n=12,m=6,w=2$, the zero-slack blocks are $(1,3),(2,2),(3,1)$. There are three lists at zero and six labelled subsets. The first and last blocks are shifts, giving two rotation classes. At $n=13$ the slack sum jumps to four. The calculation now gives 78 lists at zero and 169 labelled subsets. Comparing only the two evenly rounded constructions would miss this change in multiplicity.

\lead{Computational checks.}
The Python program stores the multiplicities of $a(y)$ for each slack sum. It independently enumerates subsets for $3\le m\le n\le13$ and $2\le w<m$, computes distances directly and normalizes rotations by translating each occupied site to zero. The tables report the optimum $B$, total slack $s$ and three counts. Lean 4.19.0 checked the sliding identity and the division step for class levels twice. The full correspondence and enumeration are outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{6 beacons with 1 loss}
The step has 2 cycles of length 3. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
6&2&0&1&1&1\\
7&3&4&6&7&1\\
8&3&2&9&12&2\\
9&3&0&2&3&1\\
10&4&4&42&70&8\\
11&4&2&18&33&3\\
12&4&0&3&6&2\\
13&5&4&78&169&13\\
14&5&2&27&63&5\\
15&5&0&4&10&2\\
16&6&4&114&304&20\\
17&6&2&36&102&6\\
18&6&0&5&15&3\\
19&7&4&150&475&25\\
20&7&2&45&150&8\\
21&7&0&6&21&3\\
22&8&4&186&682&32\\
23&8&2&54&207&9\\
24&8&0&7&28&4\\
25&9&4&222&925&37\\
26&9&2&63&273&11\\
27&9&0&8&36&4\\
28&10&4&258&1204&44\\
29&10&2&72&348&12\\
30&10&0&9&45&5\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 3. At those sizes the gaps repeat a block of 2 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{7 beacons with 2 consecutive losses}
The step has 1 cycle of length 7. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
7&3&0&1&1&1\\
8&4&4&7&8&1\\
9&4&1&7&9&1\\
10&5&5&42&60&6\\
11&5&2&28&44&4\\
12&6&6&147&252&21\\
13&6&3&84&156&12\\
14&6&0&1&2&1\\
15&7&4&210&450&30\\
16&7&1&7&16&1\\
17&8&5&462&1122&66\\
18&8&2&28&72&4\\
19&9&6&924&2508&132\\
20&9&3&84&240&12\\
21&9&0&1&3&1\\
22&10&4&210&660&30\\
23&10&1&7&23&1\\
24&11&5&462&1584&66\\
25&11&2&28&100&4\\
26&12&6&924&3432&132\\
27&12&3&84&324&12\\
28&12&0&1&4&1\\
29&13&4&210&870&30\\
30&13&1&7&30&1\\
31&14&5&462&2046&66\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 7. At those sizes the gaps repeat a block of 1 entry. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{8 beacons with 3 consecutive losses}
The step has 4 cycles of length 2. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
8&4&0&1&1&1\\
9&5&4&8&9&1\\
10&5&0&4&5&1\\
11&6&4&40&55&5\\
12&6&0&10&15&3\\
13&7&4&112&182&14\\
14&7&0&20&35&5\\
15&8&4&240&450&30\\
16&8&0&35&70&10\\
17&9&4&440&935&55\\
18&9&0&56&126&14\\
19&10&4&728&1729&91\\
20&10&0&84&210&22\\
21&11&4&1120&2940&140\\
22&11&0&120&330&30\\
23&12&4&1632&4692&204\\
24&12&0&165&495&43\\
25&13&4&2280&7125&285\\
26&13&0&220&715&55\\
27&14&4&3080&10395&385\\
28&14&0&286&1001&73\\
29&15&4&4048&14674&506\\
30&15&0&364&1365&91\\
31&16&4&5200&20150&650\\
32&16&0&455&1820&116\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 2. At those sizes the gaps repeat a block of 4 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{9 beacons with 5 consecutive losses}
The step has 3 cycles of length 3. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
9&6&0&1&1&1\\
10&7&3&9&10&1\\
11&8&6&45&55&5\\
12&8&0&3&4&1\\
13&9&3&45&65&5\\
14&10&6&243&378&27\\
15&10&0&6&10&2\\
16&11&3&108&192&12\\
17&12&6&657&1241&73\\
18&12&0&10&20&4\\
19&13&3&198&418&22\\
20&14&6&1287&2860&143\\
21&14&0&15&35&5\\
22&15&3&315&770&35\\
23&16&6&2133&5451&237\\
24&16&0&21&56&7\\
25&17&3&459&1275&51\\
26&18&6&3195&9230&355\\
27&18&0&28&84&10\\
28&19&3&630&1960&70\\
29&20&6&4473&14413&497\\
30&20&0&36&120&12\\
31&21&3&828&2852&92\\
32&22&6&5967&21216&663\\
33&22&0&45&165&15\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 3. At those sizes the gaps repeat a block of 3 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{10 beacons with 4 consecutive losses}
The step has 5 cycles of length 2. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
10&5&0&1&1&1\\
11&6&5&10&11&1\\
12&6&0&5&6&1\\
13&7&5&70&91&7\\
14&7&0&15&21&3\\
15&8&5&252&378&26\\
16&8&0&35&56&7\\
17&9&5&660&1122&66\\
18&9&0&70&126&14\\
19&10&5&1430&2717&143\\
20&10&0&126&252&26\\
21&11&5&2730&5733&273\\
22&11&0&210&462&42\\
23&12&5&4760&10948&476\\
24&12&0&330&792&66\\
25&13&5&7752&19380&776\\
26&13&0&495&1287&99\\
27&14&5&11970&32319&1197\\
28&14&0&715&2002&143\\
29&15&5&17710&51359&1771\\
30&15&0&1001&3003&201\\
31&16&5&25300&78430&2530\\
32&16&0&1365&4368&273\\
33&17&5&35100&115830&3510\\
34&17&0&1820&6188&364\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 2. At those sizes the gaps repeat a block of 5 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{12 beacons with 3 consecutive losses}
The step has 4 cycles of length 3. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
12&4&0&1&1&1\\
13&5&8&12&13&1\\
14&5&4&30&35&3\\
15&5&0&4&5&1\\
16&6&8&405&540&36\\
17&6&4&168&238&14\\
18&6&0&10&15&3\\
19&7&8&2124&3363&177\\
20&7&4&495&825&43\\
21&7&0&20&35&5\\
22&8&8&6438&11803&541\\
23&8&4&1092&2093&91\\
24&8&0&35&70&10\\
25&9&8&14640&30500&1220\\
26&9&4&2040&4420&172\\
27&9&0&56&126&14\\
28&10&8&28026&65394&2344\\
29&10&4&3420&8265&285\\
30&10&0&84&210&22\\
31&11&8&47892&123721&3991\\
32&11&4&5313&14168&446\\
33&11&0&120&330&30\\
34&12&8&75534&214013&6305\\
35&12&4&7800&22750&650\\
36&12&0&165&495&43\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 3. At those sizes the gaps repeat a block of 4 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{14 beacons with 6 consecutive losses}
The step has 7 cycles of length 2. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
14&7&0&1&1&1\\
15&8&7&14&15&1\\
16&8&0&7&8&1\\
17&9&7&168&204&12\\
18&9&0&28&36&4\\
19&10&7&924&1254&66\\
20&10&0&84&120&12\\
21&11&7&3432&5148&246\\
22&11&0&210&330&30\\
23&12&7&10010&16445&715\\
24&12&0&462&792&66\\
25&13&7&24752&44200&1768\\
26&13&0&924&1716&132\\
27&14&7&54264&104652&3876\\
28&14&0&1716&3432&246\\
29&15&7&108528&224808&7752\\
30&15&0&3003&6435&429\\
31&16&7&201894&447051&14421\\
32&16&0&5005&11440&715\\
33&17&7&354200&834900&25300\\
34&17&0&8008&19448&1144\\
35&18&7&592020&1480050&42288\\
36&18&0&12376&31824&1768\\
37&19&7&950040&2510820&67860\\
38&19&0&18564&50388&2652\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 2. At those sizes the gaps repeat a block of 7 entries. The counts in the last column identify rotations and retain the direction of travel.
\clearpage\subsection*{15 beacons with 4 consecutive losses}
The step has 5 cycles of length 3. The middle columns distinguish a beacon fixed at zero from freely placed beacons.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&$B$&$s$&at zero&labelled&rotations\\\midrule
15&5&0&1&1&1\\
16&6&10&15&16&1\\
17&6&5&45&51&3\\
18&6&0&5&6&1\\
19&7&10&885&1121&59\\
20&7&5&378&504&26\\
21&7&0&15&21&3\\
22&8&10&7080&10384&472\\
23&8&5&1485&2277&99\\
24&8&0&35&56&7\\
25&9&10&29781&49635&1987\\
26&9&5&4095&7098&273\\
27&9&0&70&126&14\\
28&10&10&87780&163856&5852\\
29&10&5&9180&17748&612\\
30&10&0&126&252&26\\
31&11&10&207645&429133&13843\\
32&11&5&17955&38304&1197\\
33&11&0&210&462&42\\
34&12&10&423720&960432&28248\\
35&12&5&31878&74382&2126\\
36&12&0&330&792&66\\
37&13&10&778125&1919375&51875\\
38&13&5&52650&133380&3510\\
39&13&0&495&1287&99\\
\bottomrule\end{tabular}\end{center}
\lead{Zero slack.} In these rows the average bound is integral whenever $n$ is divisible by 3. At those sizes the gaps repeat a block of 5 entries. The counts in the last column identify rotations and retain the direction of travel.
\par\smallskip Direct comparison covered 286 triples of parameters.

\end{document}